\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{xcolor,amsmath,amssymb,amsthm,hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}

\newcommand{\val}{\nu_p}
\title{Minimum determinant products for integral tensor restrictions\\[3pt]
\large A local--global gap for a split projective frame}
\author{Ben Krueger\\\small Research direction and curation\\
\small Mathematical development and manuscript by OpenAI Codex}
\date{}
\begin{document}
\maketitle\vspace{-8mm}
\begin{abstract}
For weighted diagonal tensors whose first factors form a projective frame over the integers, we compute the least product of the absolute determinants of three integral factor maps carrying one tensor to another. In every fixed format $(r-1)\times r\times r$ with $r\ge3$, the ratio of this minimum to the product of its primewise analogues assumes every positive integer value. The obstruction is the requirement that one permutation work at all primes. We also bound each exponent of the ratio using the spreads of the source and target valuations.
\end{abstract}
\section{An example and the result}
Work first with three lines spanned by $(1,0),(0,1),(-1,-1)$. Put an independent weight on each line and mark each term by its own diagonal matrix unit. From weights $(2,3,1)$ to $(6,6,36)$ the least index is $72$. The separate local minima have product $36$. We explain why no choice of nondiagonal matrices can close the gap.

\begin{center}
\begingroup\small
\definecolor{sea}{RGB}{0,95,94}\definecolor{clay}{RGB}{171,63,24}
\setlength{\unitlength}{1bp}
\newcommand{\lab}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\match}[1]{\put(#1,0){\begin{picture}(105,110)
\lab{9}{84}{$2$}\lab{9}{57}{$3$}\lab{9}{30}{$1$}
\lab{94}{84}{$36$}\lab{94}{57}{$6$}\lab{94}{30}{$6$}
\put(21,30){\vector(1,0){60}}
\end{picture}}}
\begin{picture}(414,124)
\color{sea}
\lab{59}{116}{\textsc{Frame in $\mathbb Z^2$}}
\lab{209}{116}{\textsc{At $p=2$}}
\lab{356}{116}{\textsc{At $p=3$}}
\put(132,14){\color{black!25}\line(0,1){84}}
\put(282,14){\color{black!25}\line(0,1){84}}
\put(58,57){\vector(1,0){39}}\put(58,57){\vector(0,1){39}}
\put(58,57){\vector(-1,-1){33}}
\lab{106}{57}{$v_1$}\lab{46}{93}{$v_2$}\lab{17}{23}{$v_3$}
\lab{59}{5}{$v_1+v_2+v_3=0$}
\match{157}\match{304}
\put(178,57){\vector(1,0){60}}
\put(325,84){\vector(2,-1){56}}
\color{clay}\linethickness{1.25pt}
\put(178,84){\vector(1,0){60}}
\put(325,57){\vector(2,1){56}}
\lab{209}{5}{$k=2,\quad \nu_2(108)=2$}
\lab{356}{5}{$k=3,\quad \nu_3(72)=2$}
\end{picture}
\par\medskip
\begin{minipage}{.95\linewidth}\small
\textbf{Figure 1.} The three frame vectors and two optimal matchings.
Each arrow pairs a source weight with a target weight. The heavy arrows
compete for the same target. The local product $2^2 3^2=36$ uses
both choices, whereas the best single matching costs $72$.
\end{minipage}
\endgroup
\end{center}
For $r\ge3$ let $v_1,\dots,v_{r-1}$ be the standard basis of $\Z^{r-1}$ and $v_r=-\sum_{i<r}v_i$. Write $e_i$ for the standard basis of $\Z^r$. For a positive integer list $a$ of length $r$ set
\[
 T(a)=\sum_i a_i v_i\otimes e_i\otimes e_i .
\]
An arrow over $R=\Z$ or $\Z_p$ is a triple $(C,A,B)$ of square matrices over $R$ of respective sizes $r-1,r,r$ with nonzero determinants and
$(C\otimes A\otimes B)T(a)=T(b)$.
Write $D$ for the least absolute determinant product over $\Z$, and $c_p$ for the least valuation of that product over $\Z_p$. Empty minima are infinite. Put $L=\prod_p p^{c_p}$, infinite if any local problem is infeasible. If $D$ is finite, localization gives $L\mid D$.
\begin{theorem}\label{family}
Let $1<u<v$ be coprime, $m=uv$, $a=(u,v,1,\ldots,1)$ and $b=(m^2,m,\ldots,m)$. Then
\[
 L=m^{r-1},\qquad D=u m^{r-1}.
\]
With the same source and the alternative target $(m,1,\dots,1)$ one has $L=1$ and $D=\infty$.
\end{theorem}
Taking $v=u+1$ realizes every integer ratio above one. Equal source and target give ratio one.
\section{Reduction to divisibility}
\begin{lemma}\label{reduction}
For $R=\Z$ or $\Z_p$, every arrow has a permutation $\sigma$ and a nonzero $k\in R$ satisfying $k a_i\mid b_{\sigma(i)}$ for every $i$. These conditions suffice. Up to a unit the determinant product is $Q/k$, where $Q=\prod_i b_i/\prod_i a_i$.
\end{lemma}
\begin{proof}
Over the fraction field contract with a variable covector $x$. Then
\[
 A\,\mathrm{diag}(a_i x(Cv_i))B^t=\mathrm{diag}(b_j x(v_j)).
\]
Taking determinants and factoring in the polynomial ring matches the distinct lines, giving $Cv_i=s_i v_{\sigma(i)}$. Their only relation up to scale is the sum, so every $s_i$ equals the same $k$. Any $r-1$ frame vectors form an integral basis. Thus $C=kU_\sigma$ for a unimodular matrix permuting the frame, and $k\in R$.

For each $i$ choose $x$ annihilating just $v_{\sigma(i)}$ among the frame vectors. Inside the hyperplane of covectors killing this vector, each other vanishing condition cuts out a proper subspace. Their finite union cannot cover that hyperplane over an infinite field. The right kernel is at once the line of $B^{-t}e_i$ and that of $e_{\sigma(i)}$. Varying $i$ shows that $B^{-t}$ and hence $B$ are monomial with permutation $\sigma$. The left kernels do the same for $A$. Write the nonzero entries of their $i$th columns as $\alpha_i,\beta_i$. Comparison gives
$b_{\sigma(i)}=ka_i\alpha_i\beta_i$.
Conversely take $C=kU_\sigma$, $\alpha_i=b_{\sigma(i)}/(ka_i)$ and $\beta_i=1$. Finally $C$ contributes $k^{r-1}$ up to sign, while the $r$ equations contribute $k^r$.
\end{proof}
\begin{theorem}\label{formula}
For each permutation with integral ratios let $g_\sigma=\gcd_i(b_{\sigma(i)}/a_i)$. Then $D=Q/\max g_\sigma$ if such a permutation exists. Define
\[
 h_p=\max_{\sigma\in S_r}\min_i\big(\val(b_{\sigma(i)})-\val(a_i)\big).
\]
If $h_p<0$ there is no local arrow. Otherwise $c_p=\val(Q)-h_p$. In the finite case
\[
 \frac{D}{L}=\frac{\prod_p p^{h_p}}{\max_\sigma g_\sigma}.
\]
\end{theorem}
\begin{proof}
Apply the lemma. The greatest allowed positive integral scale for a fixed feasible permutation is its gcd. Locally only the valuation matters and every permutation competes. Outside the prime support of the lists the two local exponents vanish. Multiplying the local formulas gives the claim.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{family}]
Here $Q=m^r$ and every permutation is feasible. Sending $u$, $v$ or a unit weight to the large target gives gcd $u$, $v$ or $1$, respectively. Their least common multiple is $m$, which therefore equals $\prod_p p^{h_p}$. The greatest single gcd is $v$. For the alternative target each prime can match its sole nonunit source to $m$ if needed, with all ratios units locally. Globally both $u$ and $v$ require this one destination.
\end{proof}
\section{A bound on the primes that can contribute}
Write $s_p(a)=\max_i\val(a_i)-\min_i\val(a_i)$ and similarly for $b$. For finite $D$,
\[
 0\le\val(D/L)\le\min\{s_p(a),s_p(b)\}.
\]
Indeed fix a global maximizing permutation. Changing it alters each paired difference by at most $s_p(b)$ when indexed by source, and at most $s_p(a)$ when indexed by destination. Taking minima preserves either bound. Thus only primes with variation on both sides can contribute. The bound at a prescribed prime $p$ is attained at any positive exponent $t$ by taking $u=p^t$ and $v=u+1$ in Theorem~\ref{family}.

\section{Computing the gap}
The maximum defining $h_p$ is a bottleneck assignment problem \cite{assignment}. It maximizes the smallest paired valuation difference. For a fixed prime, sort the source and target valuations separately into increasing order, writing them as $x_i$ and $y_i$. Then $h_p=\min_i(y_i-x_i)$. Indeed, for $x_i\le x_j$ and assigned values $Y_i>Y_j$, both differences after swapping are at least $Y_j-x_j$. Uncrossing all inversions therefore attains the maximum. This sorting may require a different permutation at each prime.

For the opening example $Q=216$. Only the choice of source for $36$ matters since the two $6$'s are interchangeable.
\begin{center}
\begin{tabular}{c|ccc}
Source sent to $36$ & $2$ & $3$ & $1$\\\hline
Largest scale & $2$ & $3$ & $1$\\
Least index & $108$ & $72$ & $216$\\
Valuations at $2,3$ & $(2,3)$ & $(3,2)$ & $(3,3)$
\end{tabular}
\end{center}
\begin{center}
\begin{minipage}{.49\linewidth}
\centering\small
\setlength{\unitlength}{1bp}
\begin{picture}(180,117)
\definecolor{sea}{RGB}{0,95,94}\definecolor{clay}{RGB}{171,63,24}
\newcommand{\atpt}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\put(27,19){\vector(1,0){135}}\put(27,19){\vector(0,1){93}}
\atpt{174}{19}{$\nu_2$}\atpt{14}{107}{$\nu_3$}
\atpt{62}{9}{$2$}\atpt{122}{9}{$3$}\atpt{17}{43}{$2$}\atpt{17}{87}{$3$}
{\color{black!35}\put(27,43){\line(1,0){95}}\put(27,87){\line(1,0){95}}
\put(62,19){\line(0,1){68}}\put(122,19){\line(0,1){68}}}
\color{sea}
\put(62,87){\circle*{5}}\put(122,87){\circle*{5}}\put(122,43){\circle*{5}}
\atpt{62}{99}{$108$}\atpt{122}{99}{$216$}\atpt{137}{43}{$72$}
\color{clay}
\put(62,43){\circle{8}}\atpt{62}{43}{$\times$}\atpt{77}{32}{$36$}
\end{picture}
\end{minipage}\hfill
\begin{minipage}{.48\linewidth}
\small\textbf{Figure 2.} Each filled point records the two prime exponents of a branch minimum. The coordinatewise minimum $(2,2)$, marked by a cross, is missing. Every attainable product divides $Q=216$, so these two exponents determine it. The least attainable product is $72$, twice the local product.
\end{minipage}
\end{center}
\section{Scope and provenance}
The permutation and scaling rigidity over the fraction field also follows from Kruskal uniqueness \cite{rhodes} since the three Kruskal ranks sum to $3r-1\ge2r+2$. Matrix pencils are classical in the two-slice case \cite{cms}. Wood \cite{wood} treats integral binary-form data, and Huffstutler \cite{huff} studies integral isomorphism in format $2\times3\times3$. The question here concerns the minimum nonunit index on a split family. We make no claim of priority.

Qwen suggested studying indices of the factor maps. Ben Krueger directed the inquiry. OpenAI Codex developed the proofs, checks and text. Claude (Opus 5.6) reviewed the draft and suggested clarifications. This revision extends the three-line calculation in the \href{https://github.com/nemonesciat/Arithmetic-Tensor-Geometry/tree/main/notes/visibility}{ATG research notes, LXXI}. Changing the sign of the final frame vector on both sides is a unimodular change on the marking leg. \par\smallskip\noindent\textbf{Formal verification.} \IfFileExists{anc/FrameGap.lean}{The accompanying file \texttt{anc/FrameGap.lean} uses Lean 4.24.0.}{The proof uses Lean 4.24.0.} In the namespace \texttt{ATG.FrameCost}, \texttt{criterion} proves the divisibility and determinant characterization of Lemma~\ref{reduction} for arbitrary nonzero weights over any integral domain. It uses adjugates to isolate columns of the tensor slices. The declaration \texttt{frameGap} proves Theorem~\ref{family} for both targets and all $r\ge3$. Theorem~\ref{formula}, the spread bound and the sorting argument remain manuscript proofs.
\raggedright
\end{document}